\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,geometry,booktabs,tabularx}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Mixed subdivisions and obstructions to contiguous SI-orderings in graphic matroids},pdfauthor={Robert Barritz}}
\PaperTitle{Mixed subdivisions and obstructions to contiguous SI-orderings in graphic matroids}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{25 December 2026}
\begin{document}
\PaperTitleBlock

\begin{abstract}
A subsequence-interchangeable ordering of two complementary spanning trees pairs their edges so that exchanging any interval of pairs in the source tree gives a spanning tree. We characterize which such orders extend to all source subdivisions in contiguous blocks, using a directed reachability test. Each of two rank-11 factors admits a compatible order, but their union at one vertex does not. One explicit expansion rules out every contiguous lift of every old order, even allowing the matching inside each block to change. Yet this expansion and every mixed expansion of the same core admit unrestricted orders. We also prove existence for every mixed expansion from at most six old vertices, and for all complementary pairs with at most six vertices of combined degree at least four. In particular, any two graphic or cographic bases at distance at most nine admit such an ordering.
\end{abstract}

\PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} Theorems A--D remain provisional. We rebuilt the proofs in stages and replayed the declarations separately. The subdivision results take the labelled paths and their incidences as input. AI reviewers checked the free-pairing correction. No qualified human examination is recorded. Such examination is still needed for established status.}

\section{Orders and lifts}

Baumgart conjectured that every pair of complementary spanning trees admits a subsequence-interchangeable (SI) ordering \cite[Conjecture 8]{baumgart}. He proved the wheel case \cite[Theorem 5.11]{baumgart}. In matroid language the conjecture says that every graphic matroid is subsequence-interchangeably base orderable (SIBO) \cite[Conjecture 1.3]{gmosy}. Theorem C below rules out a particular way of lifting orders. Theorem D gives an SI ordering of the very child used in Theorem C.

We use finite edge-labelled multigraphs. Give each physical edge a distinct label, including edges with the same endpoints that occur in different trees. Write the paired destination and source edges as $(a_i,b_i)$ for $0 \le  i < r$. Call each pair a token. Start each test afresh from the same source tree. For every interval $[l,h)$ with $0\le l\le h\le r$, retain every $b_i$ outside the interval and take $a_i$ at every position inside it. The word is SI when every one of these selections is a spanning tree. In particular the empty and full intervals select the source and destination trees.

A \textbf{source-only expansion} replaces each $b_p$ by a path with the same endpoints. Each new internal vertex is joined by one new destination edge (a spoke) to an old vertex (its cap). Length one is allowed. There are no further subdivisions at this stage. The expanded trees are complementary, meaning they use disjoint sets of physical labels on the same vertex set. A \textbf{contiguous lift} of one chosen old word has successive blocks in old word order. Block $p$ uses precisely the segments of the path replacing $b_p$ on the source side and $a_p$ together with that path's spokes on the destination side. Independently in each block, the two lists may be permuted arbitrarily. This permits every internal matching as well as every order.

A \textbf{mixed expansion} starts with a source-only expansion. Subdivide any resulting destination edges, including the spokes, and join each additional vertex to an old vertex by one source edge. The paths replacing the first-stage spokes are called arms. In the construction a \textbf{marker} is the token pairing a source segment with the spoke at a new source-path vertex, or with the first segment of its arm. All new vertices are distinct. Each new edge has its own label. First use the ordered path and cap data to build the \textbf{middle word}, consisting of the old blocks in order except for the moves in Section 7. Place extra tokens for arm interiors outside this word. Section 5 identifies these labels with actual vertices and edges.

\subsection{Results and proof structure}

The fixed-word test assigns each \textbf{request}, a pair of caps on opposite initial shores of one source edge, to the left or right of its token. A cap that changes shore can rule out one side. Two requests can force one another through a test of just three components. The resulting implications determine whether the construction in Section 4 can run for every choice of caps.

\textbf{Theorem A (fixed word).} For an SI word, the directed test in Section 2 characterizes whether every source-only expansion admits an SI contiguous lift of that word. It suffices to test simultaneous expansions with zero or two new vertices on each source path. A word passing the test also gives an SI construction for every mixed expansion.

\textbf{Theorem B (small cores and distance).} Every mixed expansion of a complementary pair on at most six old vertices admits SI. More generally every complementary pair with at most six vertices of combined degree at least four admits SI. In particular any two bases of a graphic or cographic matroid at distance at most nine admit SI. Here distance is the size of either set difference. The proof uses a finite bank only on six vertices, together with arbitrary-length constructions and reductions (Sections 4--5).

\textbf{Theorem C (failure of universal selection).} The two-factor core in Section 3 has rank 22. Each of its factors has a word passing the test of Theorem A, but every SI word of the whole core fails it. Moreover there is a single explicit source-only expansion of this core with no SI contiguous lift of any old SI word (Section 6).

\textbf{Theorem D (unrestricted existence on the same family).} Every mixed expansion of the core in Theorem C admits SI. In particular its fixed obstruction child does. Section 7 gives the schedule, moving parts of at most two source paths. The distinction between Theorems C and D is the freedom to distribute the physical labels across the old block boundaries.

\subsection{Relation to earlier work}

Garamv\"olgyi, Mizutani, Oki, Schwarcz and Yamaguchi use the interval formulation in their work on proximity \cite{gmosy}. Baumgart treats local splitting and combines orders of a bispanning subgraph and its contraction \cite[Theorems 5.6--5.8]{baumgart}. We prove the projection used here directly. Our obstruction concerns a single expansion against every parent word, even with unrestricted choices inside blocks.

The previous distance bound is eight \cite[Theorem 1.1]{distance}. The six-vertex construction in \cite[Theorem 4.1]{attachment} treats ordinary one-colour expansions. The same paper gives a conditional cubic reduction \cite[Theorem 7.7]{attachment}. Here the second colour can subdivide the first stage's new spokes as well as old edges. The single-cycle repair obstruction in \cite[Theorem 1.1]{repair} starts from a specified supported matching, whereas Theorem C quantifies over all parent matchings. Prescribed first exchanges \cite{prescribed} impose a different constraint on the order.

\section{Which way can a block face?}

At position $p$, delete $b_p$ from the all-source tree. Its two components give the initial shore bits, with the order determined by the stored endpoints of $b_p$. A request specifies a cap in each shore. To test whether it can face left, exchange an adjacent old interval ending immediately before $p$, leave the token at $p$ removed, and test the cap bits in the resulting two-component forest. Use every length of such an interval, including zero. Facing right uses the adjacent intervals that start just after $p$. The bits are defined by reachability to the same physical endpoints of $b_p$ in each test.

\noindent\textbf{Lemma 1. Arrows and the assignment criterion.} The requests admit an assignment obeying their side restrictions and all arrows exactly when no directed path leads from a forced-right request to one forbidden on the right.

\noindent\textit{Proof.} For two request positions $p<q$, first exchange all positions strictly between them and omit both boundary tokens. The resulting forest has three components, since it is an interval tree with its two boundary source edges removed. Each request gives two star edges, formed by pairing one of its caps with the original opposite endpoint. Put an arrow from the earlier request to the later request if some choice of one star from each fails to join the three components into a tree. An arrow is the implication that assigning right to the earlier request forces the later request to be assigned right.

A request with no allowed left side forces a right assignment. A request with no allowed right side forbids a right assignment. The assignment obstruction is a directed path from a forced-right request to a request forbidden on the right, including a length-zero path. Any such path forces its last vertex right, which is impossible. Conversely, the vertices reachable from the forced set give the least possible right set. If it avoids the forbidden set, assign all its vertices right and the others left. This proves the assignment criterion without limiting the number of requests or assuming that requests at different caps are independent.

\subsection{The fixed-word criterion}

Orient each source edge $b_p$ from $u_p$ to $v_p$, with initial bits 0 and 1. A request $(p;z,o)$ has a zero cap $z$ and a one cap $o$. The two stars are $u_po$ and $zv_p$. A side is allowed precisely when both stars reconnect every test forest on that side. The test is equivalent to demanding that both caps retain their initial bits, since the two source endpoints serve as the references for those bits. Call an ordering \textbf{compatible} if its requests have an assignment obeying all the side and arrow constraints. We show that it is compatible if and only if every source-only subdivision admits an SI contiguous lift of this ordering. In the necessity direction the subdivision can be restricted to two new vertices at each of some positions. In the sufficiency direction we will also allow the second stage of subdivision in Section 1.

\noindent\textbf{Lemma 2. Shore retention.} Both destination endpoints retain their initial bits in every adjacent test. The same holds for any pair initially on opposite shores that remains separated throughout the test.

\noindent\textit{Proof.} Orient $a_p$ from its zero endpoint $x$ to its one endpoint $y$. At any stage in the test, inserting either $a_p$ or $b_p$ gives an interval tree. Thus the forest has two components, separating $u_p$ from $v_p$ and $x$ from $y$.

Start with the empty adjacent interval. Suppose the paths from $u_p$ to $x$ and from $v_p$ to $y$ exist in the current forest. They lie in disjoint components. Extending the test by one position deletes just one edge and adds one, so at least one of these paths survives. Since the two endpoint pairs are again separated in a two-component forest, the surviving association forces the other one. Induction proves the assertion. This argument applies to a physical child word too.

\noindent\textbf{Inversion block.} Of the 36 possible local lists exactly four pass the internal interval tests. Each exposes both stars on one side, even with free matching. The path and cap bits are
\[u_p \mathrel{\overset{s_0}{-}} y_1 \mathrel{\overset{s_1}{-}} y_2 \mathrel{\overset{s_2}{-}} v_p \qquad (0,1,0,1).\]

\noindent\textit{Proof.} For a forbidden path, introduce the following block at each of its positions. The arrows strictly increase positions, so no position needs two requests. Replace $u_pv_p$ by the path $u_p,y_1,y_2,v_p$, with segments $s_0,s_1,s_2$ in order. The new destination spokes are $y_1o$ and $y_2z$. The two expanded trees are obtained by subdivision in one colour and leaf addition in the other. When we test a block, every other block is either untouched or fully selected, so its extra vertices can be suppressed or removed as leaves.

The root token is the one using $a_p$. The two new vertices have initial cap bits 1 then 0, so the order of these bits is opposite to the order of the endpoints. By singleton feasibility the mate of $y_1o$ is $s_1$ or $s_2$, and that of $y_2z$ is $s_0$ or $s_1$. If the root lies between the spokes, select the root and either neighbour. The omitted spoke vertex must touch the surviving segment. Applying this to each omission forces both mates to be $s_1$. Thus both spokes are on one side. Read them from the outside toward the root. Omitting the outer one forces its mate to be $s_1$. If that spoke is $y_1o$, the other mate is $s_0$ and the root gets $s_2$. The first and then the first two exchanges supply $u_po$ and $zv_p$, respectively. For $y_2z$ outer, the other mate is $s_2$ and the root gets $s_0$, exposing the same stars in reverse order.

For clarity, write $d=y_1o$, $e=y_2z$ and $f=a_p$, with subscripts denoting segment mates. The possible lists inside the block are
\[(d_1,e_0,f_2),\quad(e_1,d_2,f_0),\quad(f_2,e_0,d_1),\quad(f_0,d_2,e_1).\]
The last two reverse the first two. To check sufficiency, in either of the first two lists the two nonroot singletons and their union leave a connection across the initial cut. The two singleton connections are $u_po$ and $zv_p$ in either order. With both selected the connection is $zv_p$ in the first list and $u_po$ in the second. In a selection containing the root, each path piece attaches once and $f$ joins the two shores. For instance, in the first list, taking $d_1$ separates the two new vertices and supplies the connection $u_po$. Taking $e_0$ as well replaces it by $zv_p$.

The outside end of this list determines its side. The physical labels in the original block are all different, even if some of the caps are original endpoints. By extending either exposure through any adjacent interval of whole blocks, both stars have to pass all the side tests. At two inward-facing ends one may independently take either exposure, with all strictly intervening blocks selected. Thus every arrow constraint is necessary. The forbidden path makes these conditions inconsistent, proving the necessity of compatibility even with unrestricted matching and ordering within each block.

For sufficiency, at each position and side form a \textbf{palette} of the old source and destination endpoints and all caps occurring in requests assigned to that side. All these vertices retain their bits on that side. Allow any opposite-bit pair from the palette as a boundary edge.

\noindent\textbf{Completed palette test.} Under a valid assignment, any earlier right and later left boundary edges from these palettes join the middle forest into a tree.

\noindent\textit{Proof.} To see why the two-star tests suffice, contract the three components of the middle forest at $p<q$. Name the components $X,M,Y$ so that $b_p$ has type $XM$ and $b_q$ has type $MY$. By the individual tests a right edge at $p$ has type $XM$ or $XY$, and a left edge at $q$ has type $MY$ or $XY$. Failure requires two edges of type $XY$.

A right edge of type $XY$ uses a vertex of $Y$ that cannot be an endpoint of $b_p$. If it is a request cap, the star using that cap and the $X$ endpoint of $b_p$ also has type $XY$. If it is an endpoint of $a_p$, that edge itself has the required type by the individual test. The left edge at $q$ has the analogous witness. Two star witnesses violate an arrow. A star and an old destination witness violate the individual test for the star extending through the other position. For example, if the old edge at $q$ joins $X$ to $Y$, adding it to the middle forest puts the two ends of the star at $p$ in one component. The test at $p$ with $q$ included therefore fails. Two old destination witnesses violate SI of the full old interval. This proves the completed palette test. Section 4 builds the actual blocks so that their partial selections obey it.

\section{What the rank-22 example excludes}

Use two copies of a factor on vertices 0 through 11, identifying just vertex 0. The source tree of a factor is the path $0,1,\ldots,11$. In the destination tree take the hub edge 0--11, the edges from 0 to the positive even vertices, and the edges from 11 to the odd vertices below 11. Keep the two sets of physical edge labels distinct even when their endpoints agree.

The two copies together form a complementary spanning-tree pair of total rank 22. The vertex 0 is the only shared vertex, so every path within a copy in the full source tree stays in the copy. We show that every SI word of this pair has a forbidden request path of length zero or one. We first analyze a word on just one factor. The aim is to find a token whose one shore has a bad vertex on each side, unless there is already a request forbidden on both sides. In one factor write $b_i=(i-1,i)$, $F=(0,11)$, $P_i=(0,i)$ for even $i$, and $S_j=(j,11)$ for odd $j<11$. The token containing $F$ separates the two wings. In each wing, inward means toward that token. Singleton tests require $P_i$ to have a mate $b_k$ with $k\le i$, and $S_j$ to have a mate $b_t$ with $t>j$.

Use the auxiliary item line
\[
b_1,\ S_1,\ b_2,\ P_2,\ b_3,\ S_3,\ b_4,\ P_4,\ \ldots,\ S_9,\ b_{10},\ P_{10},\ b_{11}.
\]
Draw a span between the two items of every noncentral token. For $P_i/b_k$ take the interval of all tokens inward of it, including the central token and the opposite wing. Remove $b_k$ from its tree. The two hubs are together by $F$. The component without them contains $i$, since $P_i$ must reconnect the components. That component uses only path edges. It contains $k$ because $b_k$ reconnects the two components and its lower endpoint is on the hub side of the cut. It therefore contains the intact path from $k$ to $i$. In particular none of the items strictly inside the span belongs to the inward interval. A selected spoke there would attach a vertex of the intact path to a hub, and a selected source item would remove one of its path edges. For $S_j/b_t$ the same argument gives the intact path from $j$ to $t-1$. All interior items therefore belong to tokens farther outward on the same wing. If an interior item had a mate outside, the two spans would interlace, making each token farther outward than the other. The source mate of $F$ is also excluded from any span interior. Thus the spans are closed.

Call a vertex bad on a side if it changes its bit in at least one of the adjacent tests on that side. The inward interval just used makes 11 bad for $P_i/b_k$ and 0 bad for $S_j/b_t$. If the factor word has no request forbidden on both sides, all zero vertices at a $P$ token and all one vertices at an $S$ token must be outward-good. Indeed, any bad vertex on the opposite shore to the inward-bad hub gives a doubly forbidden request together with that hub. The source endpoints themselves remain good.

For $1\le d\le5$ group the items $S_{2d-1},b_{2d},P_{2d}$. The source mate of $F$ cannot be $b_{2d}$, since the span of $S_{2d-1}$ would enclose it. If $b_{2d}$ were paired to an earlier $S$, its span would contain $S_{2d-1}$ with no possible mate strictly inside. A later $P$ is excluded by reflection. Hence the middle item pairs with one of its neighbours. The remaining item pairs with an odd source item, enclosing the first pair on the same wing. Write $t_d,k_d$ for the source indices at $S_{2d-1},P_{2d}$, respectively.

Suppose $d<e$ are on one wing. If the $S_{2d-1}$ token is nearer the centre than the $P_{2e}$ token, then $t_d>2e$. Otherwise the outward test extending through $P_{2e}$ joins 0 and $2e$, initially opposite. This makes their request outward-forbidden, and 0 already makes it inward-forbidden. If the $P_{2e}$ token is nearer the centre, the same test through $S_{2d-1}$ gives $k_e\le2d-1$, using the inward-bad vertex 11.

In this second case the span of $P_{2e}/b_{k_e}$ contains $P_{2d}$ strictly inside. In the outward test through that token, 0 and $2d$ are joined. Since 0 is outward-good, $2d$ is outward-bad and is initially on the one shore. Thus the same one shore contains a bad vertex on each side, namely $2d$ and 11.

If there is no such $P$ token, every same-wing pair $d<e$ satisfies $t_d>2e$. Three blocks $d<e<g$ on one wing would give $t_d=2h+1$ with $h\ge g$. Since $d<e<g\le h$, the span of $S_{2d-1}$ contains blocks $h-1,h$ strictly inside it. Closure places both blocks on the same wing. Thus $t_{h-1}>2h$ by the same-wing condition, but $t_{h-1}<2h+1$ by closure. Each wing can therefore hold at most two blocks, contradicting the five blocks.

To use these witnesses on the sum, take an SI word of the two copies. Singleton feasibility keeps every token inside one factor, since its destination edge's source path lies there. Each projected interval comes from the global interval between its first and last tokens. A tree on the sum restricts to a tree in each factor, since a simple path between vertices of a factor cannot leave that factor and return through the same vertex 0. A local adjacent test also lifts to a global one by extending to the desired token, with the other factor attached only at 0. Consequently all local bad vertices remain bad. If a factor has a doubly forbidden request we are done. Otherwise choose a $P$ token as above in each factor, in global order $p<q$. Take a left-bad one vertex $x_p$ at $p$ and a right-bad one vertex $x_q$ at $q$. Each other factor is in the zero shore, so the requests
\[
(p;v_q,x_p),\qquad(q;v_p,x_q)
\]
are legal. The first forces right, the second forbids right, and their stars include two copies of $v_pv_q$. These cannot reconnect three components. This supplies the required arrow. The separate factor witness and its side assignments are given in Section 7.

For an individual forbidden path, two-marker subdivisions at its request positions force incompatible sides. Their physical source and destination label sets are spanning trees, independently of the prospective lift. The local test allows $3!\cdot3!=36$ choices in each two-marker block, by independently ordering its three destination and three source labels. The choices at distinct positions are independent. Applying this to a forbidden path of each word proves
that for every old SI word $W$ there is a physical source-only expansion $P$ with no contiguous SI lift of $W$.
Section 6 gives a single physical expansion with the stronger quantifier order. The obstruction concerns lifting a core ordering through contiguous blocks. It leaves open an SI ordering using a different distribution of the child's physical labels.

\section{Expansion from small cores}

\subsection{Constructing the blocks}

At an internal vertex of a source path, follow its arm toward the old endpoint. The \textbf{provisional cap} is that endpoint if the arm has no interior, and otherwise the old vertex joined by a source spoke to the first interior vertex of the arm.

In a source path from $u_p$ to $v_p$, record the initial bits of the provisional caps of its internal vertices. Split the string uniquely into chunks $1^h0$ and a final run of ones, possibly empty. Pair each one with the segment immediately after it and each terminal zero with the first segment of its chunk. Reserve the first segment of the final run for the root, even when that run is empty. Here a segment is paired with the spoke of the indicated internal vertex. These prescriptions use every segment once.

For a chunk with ones, use the request of the physically first one and the terminal zero. Without ones use the terminal zero and $v_p$. For a nonempty final run use $u_p$ and its first one. Put each chunk on the side assigned to its request. On either side, read from the outside toward the root in increasing path order of chunks. Within a chunk read its first one, any remaining ones, then the zero, omitting nonexistent terms. The right list is reversed when the block is written in word order.

Here is the source-path test in detail. An anchor is either an old endpoint of the path or the attachment supplied by a selected spoke. Cut the segment paired with each selected spoke. The pieces are the remaining consecutive paths, with isolated vertices allowed. Count the two old endpoints separately even when some of the caps coincide. The goal is to have just one piece with two anchors and all other pieces with one, or, when the root is selected, one anchor on every piece.

\noindent\textbf{Lemma 3. Source components.} Without the root, one piece has two anchors of opposite bits and each other piece has one. For an outside prefix the two anchors belong to the corresponding palette. With the root, each piece has one anchor.

\noindent\textit{Proof.} Consider the part of an interval in the source list. If the root is absent, it meets at most one side. A touched ordinary chunk has its zero selected except possibly at the last touched chunk in outside-to-root order. An untouched chunk gives a link across its entire length. The intervening chunks assigned to the other side are untouched even when the interval selects successive chunks on this side. In a chunk with the zero selected the first segment is cut and the last piece has the zero cap as anchor. Each intervening piece ends at a selected one and is separately anchored there. If only ones are selected, the initial piece reaches the first selected one along the physical path and the terminal piece remains connected to the end of the chunk. Each cut after a selected one separates that anchor from the next selected one, so any intervening pieces are singly anchored. The final run behaves the same way for selected ones. Thus there are zero breaks followed by at most one one break. After a zero break the path continues from its terminal zero. At a one break it reaches its first selected one and starts afresh without an anchor. Thus exactly one component has two anchors, the last selected zero or $u_p$ and the first one at the one break or $v_p$. Every other component has just one anchor. For an outside prefix of either side, any one break uses the physically first one of its chunk. Hence the two anchors are in the appropriate palette. An interval strictly inside a block only needs opposite bits.

With the root selected, the touched ordinary chunks all have their zeros selected, since both sides are now selected by suffixes of their outside-to-root lists. The root cuts the first segment of the final run. This creates a last break even if the run is empty. It separates the anchor carried forward from the ordinary chunks from the final run, whose pieces end at selected ones or at $v_p$. Every piece has one anchor, so the source list alone supplies no old connection.

\noindent\textbf{Lemma 4. Ray placement.} The following placement makes the ray pieces singly attached before the root edge is added. When that edge is selected, a prefix can expose only left-assigned ray caps and a suffix only right-assigned ray caps.

\noindent\textit{Proof.} Orient the destination path from its zero endpoint to its one endpoint. Label its interior vertices by the initial bits of their source spoke caps. Choose the segment immediately before the first one, including the far endpoint of bit one in this search, as the destination segment of the root. On each ray pair an interior vertex's outward segment with its spoke. For the nearest vertex of a nonempty ray with cap $c$, use $(p;c,v_p)$ on the zero ray and $(p;u_p,c)$ on the one ray. A ray goes on the side opposite its assignment. The block reads, from left to right,
\begin{center}\small right-assigned rays (near to far) $\mid$ left chunks $\mid$ root $\mid$ right chunks $\mid$ left-assigned rays (far to near).\end{center}
This reversal matters because a ray cap can replace an endpoint only when the root is selected and the ray is incomplete. A prefix containing the root has already taken the entire first ray. A suffix can still expose its cap. For instance, if each ray has one vertex, the right-assigned ray comes first and the left-assigned ray last. A prefix ending at the root can expose only the last ray, while a suffix starting at the root can expose only the first. Each ray vertex follows its selected outward segment or its retained spoke, giving a rooted forest. The steps along the ray advance strictly toward an old endpoint and each vertex has just one such outgoing edge or spoke. Thus all the ray pieces are singly attached before the root edge is added, even for an interval confined to a ray. When the root is selected, an incomplete ray has its nearest spoke retained. Thus the effective root edge uses the old endpoint on a complete or empty ray and the nearest cap otherwise. The two bits are opposite. A prefix containing the root has completed every preceding ray, so only left-assigned ray caps can appear. A suffix has the reflected property.

Remove singly attached pieces and replace the remaining connection between old vertices by an \textbf{effective edge}. The concatenated blocks now pass every interval test. If the interval lies in one block, its effective edge reconnects the initial cut. Otherwise the first block supplies a suffix edge, the last supplies a prefix edge, and all intermediate blocks are full. Contract the singly attached pieces. The remaining forest is exactly the two-boundary forest of Section 2, even if either boundary root is absent. The palette argument proves treehood.

To restore a subdivided arm, use the provisional cap defined above. The marker takes the first destination segment of the arm. Pair each subsequent outward segment with the corresponding interior spoke. Put these extra tokens beyond the middle word on the side opposite the marker's position relative to the block root, in arbitrary order within each exterior collection. The extra vertices form an outward forest. If the marker is selected, its attachment is as prescribed unless the interval also selects the first extra token. In that event it crosses the block root. The affected source piece has just one anchor and can be attached at the new cap. If the marker is absent, the arm forest adds only singly attached pieces. This proves sufficiency, including the claimed fixed-word equivalence when no destination paths or arms are subdivided.

\subsection{Six old vertices}

The finite premise is that every complementary pair on six vertices has a compatible word. The certificate proof covers 2,460 simultaneous vertex-relabeling classes. For the encoding, label the vertices $0,\ldots,5$ and use the fifteen unordered endpoint pairs as edge sites in each colour. Each colour is a five-element subset forming a tree, and its labels are separate from the other colour. The bank checks a word and its compatibility on each representative and covers the labelled pairs under simultaneous relabeling. There are $6^4=1,296$ labelled trees by the Pr\"ufer correspondence, hence 1,679,616 ordered pairs. The bank records destination edges in positions 0 through 4 followed by source edges in the same token order. The coverage check starts with all $\binom{15}{5}=3,003$ site sets. It checks that each is in a rejected list of nontrees or a list of candidate trees. For every candidate source tree the certificate gives a permutation from one of six source shapes. For each shape and each candidate destination tree it gives a bank row and a single permutation sending the two trees in that row to the required pair. Check each permutation and compare the two images as sets. Composing the two permutations handles an arbitrary labelled source tree. This checks the simultaneous action, which matters because relabeling just one tree can change the answer.

For each bank word check all intervals, then at each position test the assignment of its requests by the adjacent forests of Section 2. In 2,459 rows a single split index sends all earlier positions left and the rest right. For these rows the check can use the initial cut alone. Each destination edge on the assigned side lies wholly within one initial shore. The exchanged edges therefore cannot connect the shores, and the two-component property forces both shores to remain intact. There is no arrow from a right choice to a later left choice.

The remaining row, in order, is
\[
A=(45,15,04,35,24),\qquad B=(14,05,23,03,12).
\]
The first position goes left, the last three right. At the second, send the request right precisely if its zero cap is 4. The initial one shore is $\{5\}$. In the nonempty left test it becomes $\{4,5\}$, and in the right tests it is either $\{5\}$ or $\{3,5\}$. Thus each assigned cap stays on its required side. The first position has no earlier test and the last three have no later left choice. Their right tests preserve the initial shores, as checked in the bank. Again no arrow has a right tail and a left head. This row needs no extra vertex in the expansion.

The abstract expansion theorem uses those words after transport to the physical labels. For a smaller core add common pendants with two distinct labels per pendant. A one-vertex core has no edges to subdivide and needs only the empty word. In a singleton exchange a pendant edge must be paired with its counterpart, so projecting out all such tokens preserves interval treehood. Adjacent tests and two-boundary tests on surviving positions lift to tests on the enlarged core, with the pendant selections having no effect on old connectivity. Restricting the assignment to old caps thus gives compatibility. The construction applies to arbitrary lengths on every such core.

\section{Which physical pairs reduce to these cores?}

Let $H,X,Y$ partition the vertices of a residual spanning-tree pair with no common leaf. A vertex belongs to $H$ when its degree in the two trees sums to at least four. The other two classes have degrees $(2,1)$ and $(1,2)$ in $(A,B)$, respectively. For this reduction the two trees have distinct physical labels. Thus a parallel edge of the opposite colour remains a separate label.

At one vertex use the empty word, and at two vertices use the unique token. If a common leaf is present, remove it and its two incident labels. The old interval tree is unchanged upon restriction, and the restored leaf is attached by precisely one edge whether its new token is selected or not. Appending its token therefore gives an SI word. This deletion cannot increase any remaining degree. We may now suppose the pair has more than two vertices and no common leaf. If $B$ joins $x\in X$ to $y\in Y$, smooth $y$ in $B$ and remove its unique $A$ edge. The smoothed $B$ edge is the only $B$ edge at $x$. In any SI word of the smaller pair, its mate touches $x$, since the singleton exchange must keep $x$ connected. There is at most one other $A$ edge at $x$. Reverse the word if necessary so that this second edge, when present, follows the smoothed token. The inverse split inserts a marker directly before that token. Use the half on the cap's side for the marker and the other half for the old token. Here the cap is the other endpoint of the deleted $A$ edge. The two shores are $\{x\}$ and the other old vertices, so the rule also covers a cap at $x$. For an interval selecting neither token, the child subdivides a retained edge. For an interval selecting both, the new vertex has a single selected edge. If only the old token is selected, the other source half still attaches the new vertex as a leaf. If only the new marker is selected, the remaining old exchanges end just before the old token. No destination edge in that part touches the isolated shore $x$. Removing the smoothed source edge from the old interval tree therefore has the same two shores as removing it from $B$. The retained source half and the new cap edge join the shores through $y$. Every interval in the restored word gives a tree. Both local reductions preserve the bound on $|H|$. Induction reduces the heavy-vertex theorem to residual pairs with no such $B$ edge.

In a residual pair, every vertex of $X$ is a $B$ leaf with its neighbour in $H$. The neighbour cannot be in $X$, since two adjacent leaves would exhaust a connected tree, and it cannot be in $Y$, by the preceding reduction. Delete all of $X$ from $B$, obtaining a tree on $H\cup Y$ with degree two at every vertex of $Y$. The original $A$ tree has two distinct leaves and neither lies in $X$, so $H\cup Y$ has at least two vertices. The pruned $B$ tree therefore has two distinct leaves in $H$. Suppressing $Y$ gives the source core on $H$.

In $A$, suppress $X$ first. This gives another tree on $H\cup Y$ and preserves degree one at every $Y$ vertex. Each such leaf has its neighbour in $H$, since adjacent leaves would exhaust the tree, which already has two vertices of $H$. Delete the $Y$ leaves to get the destination core on $H$. Each suppressed edge retains an ordered path of physical labels. The $A$ paths for edges that survive the deletion have endpoints in $H$. Each deleted $Y$ leaf retains its own path to $H$, namely its arm. The interiors of these paths partition $X$. The source-core paths have interiors partitioning $Y$. Paths of the same colour cannot share an interior, because each path passing through such a vertex uses two of its incident labels, and the suppressed vertex has degree two. A repeated vertex within one path would give a closed trail of distinct labels in a tree. Finally, the $B$ spokes at $X$ still have their original labels and endpoints in $H$.

This gives the mixed expansion in physical terms. Orient each source path by its two core endpoints, each destination path by the two initial shore bits of its token, and each arm from its $Y$ endpoint toward $H$. Read the interior caps along these directed paths. At a $Y$ vertex the provisional cap is the arm endpoint in $H$ if there is no internal $X$ vertex, and otherwise the $B$ neighbour in $H$ of the first internal $X$ vertex. These data identify the normalized block vertices and arm vertices with the original vertices. Consecutive path segments map in order, and cap labels map to their actual edges. The edge maps are injective because the path labels partition their respective colour lists and the original two colour lists are disjoint. This identification preserves the tree test of each interval, including its order and both colours' full coverage.

When $|H|\le 6$, the compatible-word certificate for the resulting core supplies the expanded word. This finishes the written reduction from arbitrary tree pairs to the normalized expansion theorem.

For a complementary pair on at most ten vertices, remove common leaves until the pair is trivial or has minimum combined degree three. If the residual pair has $n$ vertices and $h$ vertices of combined degree at least four, the degree sum gives $3n+h\le 4n-4$. Thus $h\le n-4\le6$, and the heavy-vertex theorem applies. Restore the deleted leaves in reverse order.

For two bases of a graphic matroid, contract their intersection and remove all other ground-set elements except their symmetric difference. The original interval subsets contain the intersection throughout, so the basis test is equivalent before and after that contraction. The reduced bases restrict to complementary spanning trees on the nontrivial connected components of the resulting graph. Each component has at most nine edges in either tree if the distance is at most nine. Concatenate the SI words from the components. The restriction of any global interval to a component is an interval, possibly empty or full, so it gives a tree there. For a cographic matroid, pass to complementary bases in its graphic dual. The physical interval exchange on complementary bases swaps the roles of the two colours and gives the complementary set at each interval.

\section{One expansion for all contiguous lifts}

The obstruction in Section 3 permits choosing the child after seeing the old word. We can instead choose a single source-only expansion before seeing either the word or the matching. The child will be specified by a rule for its labelled path segments and spokes. Its rank exceeds thirty billion, but no enumeration of its words is needed.

On each old source edge, list its new caps in alternating shore order $o_1,z_1,\ldots,o_m,z_m$. The letters $o$ and $z$ denote caps of initial bit one and zero, respectively. The cap of a spoke is an old vertex and may repeat. Give each spoke and each new segment a distinct physical label. Group the item line between its even-indexed segments into triples: a one-cap spoke, one source segment, and a zero-cap spoke. The even-indexed segments serve as gaps of this triple line. Write $T_i$ for triple $i$ and $g_j$ for gap $j$, so the line runs from $g_0$ through $T_1,g_1$ to $T_m,g_m$.

\noindent\textbf{Lemma 5. Closed spans.} In a contiguous SI lift, the root token contains the old destination edge. The tokens before and after it form the two wings. The matched spans are closed and noncrossing. Each triple lies on one wing, and the maximal spans partition the triples into consecutive intervals.

\noindent\textit{Proof.} Singleton feasibility forces mates of one-cap spokes to lie to their right and mates of zero-cap spokes to lie to their left. With the original destination token selected, a full inward interval links the two old shore hubs. For each nonroot token, compare the two intervals stopping just before and just after it. Deletion of that token's source segment leaves an intact path component away from the joined hubs. It contains the spoke vertex, so the items strictly between the two mates belong to tokens farther outward on the same wing. Thus the resulting matched spans are closed and noncrossing. The root's source segment is outside their strict interiors. The middle segment of a triple must match one of its adjacent spokes. For example, if a distant earlier one-cap spoke matched that segment, the one-cap spoke of this triple would have no admissible mate within the closed span. The zero-cap case is the reflection. The root cannot use a middle segment because one of its adjacent spokes would then enclose it. This leaves a noncrossing matching of triples to gaps, with a single unmatched gap at the root. Both tokens of a triple are on the same wing: the token using the middle segment is inside the span of the other and must be farther outward. The maximal spans partition the triples into consecutive intervals, each on a single wing. A span on triples $l$ through $r$ has outer match $g_{l-1}$ to $T_r$ or $T_l$ to $g_r$.

\noindent\textbf{Two anchors and break order.} Read a wing from the outside toward the root. An outside prefix cuts some path segments and exposes some spokes. Exactly one path component has two anchors, which have opposite bits, and all other components have one anchor. All left breaks precede all right breaks.

\noindent\textit{Proof.} The anchor count follows by contracting the unchanged old shore trees and using the tree property. It also holds for the empty prefix. The anchors of the two-anchor component are the effective endpoints. On the item line the selected positions form disjoint maximal runs, each a whole matched span. Indeed an outside prefix contains the interior of every span it uses. A selected span nested inside another selected span contributes to the same run. Two disjoint spans cannot touch with no unselected item between them: the end of one and the beginning of the next would have to use the same gap between consecutive triples. A run beginning in a gap and ending with a zero cap creates a left break. A run beginning with a one cap and ending in a gap creates a right break. Within each run the intervening isolated vertices have their own spokes. At a left break the segment before the run's first triple is cut, and the last zero spoke attaches the piece continuing to the right. At a right break it is the last gap that is cut, with the first one spoke attaching the piece arriving from the left. All left breaks precede all right breaks, since a right break followed by a left break leaves an unanchored component. The last left break and first right break give the effective endpoints, with the old path endpoints substituted when a break of that type is absent.

\noindent\textbf{Lemma 6. Exposure on a wing.} This is the crux of Theorem C. For a span between a gap and a triple, write $[l,r]$ for its block of triples. The caps $o_l$ and $z_r$ are both exposed on its wing, possibly at different prefixes. Use outside-to-root prefixes ending just before and just after the enclosing pair of this span, with all preceding wing tokens included. Each retains its initial bit in every adjacent test on that side.

\noindent\textit{Proof.} Immediately before the enclosing pair is selected, its interior is already selected. If the span runs from the gap before triple $l$ to the zero spoke of triple $r$, the interior gives a right break starting at $o_l$. Selecting the enclosing pair changes it to a left break ending at $z_r$. There can be no other right break to its left or left break to its right, by the preceding ordering condition on both selections. Equivalently, the segment just before $o_l$ survives in the first test and the segment just before $z_r$ is cut in both. In the second test the new cut before $o_l$ requires a separate attachment on its left. This attachment was already there in the first test, so $o_l$ is then the opposite anchor of that piece. The newly attached $z_r$ in the second test must connect to the opposite anchor on its right, since in the first test that same piece already had an attachment. Hence $o_l$ and $z_r$ are both exposed on that wing, at possibly different prefixes. For example, for a maximal span from $g_0$ to $T_2$, these two tests expose $o_1$ and then $z_2$. To see the prefixes explicitly, contract the two old shores to the endpoints of a path numbered 0 through 5. Write $ij$ for the edge from $i$ to $j$. Take the source and destination lists in word order as
\[
 (12,23,34,01,45),\qquad (02,15,35,04,05).
\]
The inner span from $T_1$ to $g_1$ closes at position 2. The outer span closes at position 4, just before the root. After three tokens the two-anchor connection runs through $0,1,5$, using the spoke to $o_1$. After four it runs through $0,4,5$, using the spoke to $z_2$. These are separate full prefixes, including all preceding spans. In the contracted picture the other edges are the branches $02,53,54$ at the third prefix and $02,51,53$ at the fourth. The two paths thus describe the connecting part of the tree at different times. Reversing the path and exchanging the bits proves the same assertion for the other span type. \par\smallskip\noindent\textbf{Separation.} Both anchors of each exposure remain separated throughout the adjacent test. To see this, fix the two anchors $x,y$ in initial bit order. Extend the same partial selection through any adjacent interval of whole blocks on that side. The physical path joining $x,y$ inside the partially selected block remains present. The other blocks represent the old adjacent forest: an untouched path connects its old endpoints, and a fully selected block retains the old destination edge. If this forest joined $x$ to $y$, the corresponding physical path would be edge-disjoint from the first one, giving a cycle. Thus the anchors remain separated for every length of the adjacent interval. \par\smallskip\noindent\textbf{Goodness.} Both anchors retain their initial bits relative to the fixed endpoints $u_p,v_p$ of the old source edge. By Lemma 2, extending the old test by one exchange preserves at least one of the two disjoint paths from the anchors to their reference endpoints. Separation forces the other association too. In particular an exposed cap is good on its wing, even though the two exposed caps may have been obtained at different prefixes.

\noindent\textbf{Lemma 7. Majority test.} A cap pair $(z,o)$ is forced on a common wing if at some triple $t$, $o$ has a strict majority in every backward interval ending at $t$ and $z$ has a strict majority in every forward interval starting there.

\noindent\textit{Proof.} Take the maximal span containing $t$, on triples $l$ through $r$. Suppose $o$ is absent from its exposures. For each $i$ in $[l,t]$ with $o_i=o$, the mate of $T_i$ must lie to the left, since a right mate exposes $o_i$. Likewise $g_{i-1}$, if present, must match a triple to its left, since a right mate would start a span exposing $o_i$. The only possible missing gap is $g_{l-1}$, when $T_l$ is matched to $g_r$. That match already exposes $o_l$, so $l$ is then a nonoccurrence.

Group the items as $(g_{i-1},T_i)$. Both leftward mates of an occurrence belong to other groups in $[l,t]$. They cannot belong to occurrences, whose items must also match leftward. Distinct items have distinct mates, and there are at most two items per nonoccurrence. Thus there are at least as many nonoccurrences as occurrences, contradicting strict majority on $[l,t]$. Reflect the argument on $[t,r]$ using $(T_i,g_i)$ for zero caps. The two exposures are therefore on the same wing, although their prefixes may differ.

\noindent\textbf{Forced pairs.} The following generator forces $(0,o)$ for every one cap and $(z,11)$ and $(z,\min(k+1,11))$ for every zero cap, with nonzero indices taken in the edge's own copy.

\noindent\textit{Construction and proof.} For a source edge of local index $k$ in either copy, let $Z_k$ and $O_k$ be its initial zero and one shores. Put $d=|Z_k|=k+11$, $B=2^{|O_k|}-1$, and $C=16(B+2d+4)$. Consecutive zero-cap runs, using each zero cap once as the run's symbol and starting with vertex 0, have lengths $C2^{d-1-j}$ for $0\le j<d$. At every index in the first $C$ positions of a run its zero cap has strict forward majority. A run of length $L$ is followed by a total of $L-C$ positions. At least $L-C+1$ copies therefore remain at each such index, which suffices also for intervals ending before the run ends. In the initial zero run the one-cap word begins by giving the successive one caps runs of lengths $1,2,4,\ldots$. Each last index of those runs is a strict backward majority for its symbol, since its run is longer than all earlier runs combined. Call this initial string of $B$ one caps the \textbf{boot}. This forces $(0,o)$ for every $o\in O_k$.

For every zero cap we also force its pairs with $a=11$ and $b=\min(k+1,11)$ in its own copy. If $a\ne b$, after the boot return the signed $a$-minus-$b$ count to zero. In zero run $j$ use an \textbf{excursion}, the three successive runs $a^{A_j}b^{2A_j}a^{A_j}$ with $A_j=2B+2j+2$. The signed count rises to $A_j$, falls to $-A_j$ and returns to zero. Pad the balance by alternating $a,b$, and cancel a possible final $a$ before the next excursion. After the boot, the height $2\#a-\text{length}$ differs from the signed count by the negative of the number of boot symbols other than $a,b$. The analogous statement holds for $b$ using the negative signed count. Their respective peak and trough give strict new records, including over boot and padding. Indeed the heights for the two symbols are at least $A_j-B>B$ at those extrema, whereas all boot heights are at most $B$. Beyond the boot the offset is constant, the excursions increase strictly in amplitude and the padding has signed height 0 or 1. A strict record for a symbol means that every nonempty suffix ending at that index has a strict majority of the symbol, by subtracting its earlier height. The selected indices occur in the first $C$ positions, since $2B+1+3A_j<C$. If $a=b$, use this symbol throughout following the boot. Once more than $B$ copies have been added its height strictly exceeds every boot height. These rules are fixed by the labelled source edge, independently of the prospective SI word.

For the exact child used here, take the zero caps in order $0,\ldots,k-1$ in the edge's own copy and then $1,\ldots,11$ in the other copy. Take the boot symbols in order $k,\ldots,11$ in the edge's own copy. If $a\ne b$, append exactly the absolute value of the signed boot count in copies of the less frequent symbol of the two. In every subsequent run start with one $b$ if the preceding padding ended in $a$, and start directly with the excursion otherwise. After each excursion use the prefix of $abab\ldots$ of exactly the length still needed to finish that run. The initial correction uses at most $B$ positions and every later correction at most one. Even the full excursion fits, since $2B+1+4A_j<C$.

A hypothetical contiguous lift projects to an old SI word by selecting complete blocks. Each projection onto a factor is SI. The forced pairs $(0,o)$ and $(z,11)$ enforce the same comparisons of triples that give a spanning $P$ token in each factor. Here spanning means that the span includes a whole earlier triple on the factor item line. A doubly forbidden request from this forced family would have to appear on one wing, contradicting the endpoint test. More explicitly, for two triples $d<e$ on one wing with source mates of their zero and one spokes indexed $t_d$ and $k_e$, respectively, either $t_d>2e$ or $k_e\le 2d-1$. If the first failed inequality accompanies the zero spoke nearer the root, $(0,2e)$ fails on both sides. Indeed $0$ is inward-bad there, and joining the initially opposite endpoints in the outward test changes at least one bit. If the second failed inequality accompanies the one spoke nearer the root, $(2d-1,11)$ fails on both sides by the reflected argument with 11 inward-bad. All five triples cannot fit in two wings satisfying only the first inequality. Three triples on one wing would force an outer zero-spoke span ending after the third, whose two rightmost interior triples could not in turn satisfy the first inequality. Thus each factor has a spanning $P_{2e}$ token with $k\le2d-1$ for some $d<e$. Its mate is odd since $b_{2e}$ is the only even-indexed segment available to that token. Also $d\le4$, so $k\le7$. Its inward test makes vertex 11 bad. Its outward test through $P_{k+1}$ makes $k+1$ bad, since this strict interior spoke joins that vertex to 0 and the latter retains its bit.

Let the two spanning positions be $p<q$. At $p$ the generator forces the left-bad one cap to share a wing with the nonroot source endpoint $v_q$ of the other factor. That wing must be right. At $q$ it forces the right-bad cap to share the left wing with $v_p$. The two corresponding partial selections therefore have zero endpoints $v_q$ and $v_p$. At each end the other exposed anchor has bit one. The two chosen prefixes need not expose the prescribed one cap at the same time as the zero cap. Using the same old middle interval, their one endpoints are in the nonroot components of their own respective factors. In the three-component forest with positions $p$ and $q$ removed, both effective edges join the two components away from 0. Neither meets the component containing 0. Their selections are the two partial ends of a single physical interval, contradicting SI.

There are $C(2^d-1)$ triples on each modified source edge. Each triple adds two edges per colour and the two copies share only their old root. The resulting pair has rank $22+4\sum_{k=1}^{11}C_k(2^{k+11}-1)=30,058,453,718$, where $C_k$ is the value of $C$ for edge $k$. The proof uses the generator and inequalities at its actual finite indices.

\section{An SI word that leaves the contiguous blocks}

For the same two-factor core, the obstruction of Section 6 has an unrestricted SI ordering. In fact the construction handles arbitrary mixed subdivisions of this core, including arbitrarily subdivided arms. In Section 6 each old destination edge remains a single edge. Each source path has one physical spoke at each interior vertex, with the cap given by its actual endpoint. These spokes serve as arms of length one. The old vertices, the source interiors and these spokes account for the entire graph in the realization, so the construction applies to the very same child as the obstruction.

The construction can move initial portions of two designated source paths. Whether either portion moves depends on its actual provisional caps.

Use the core word obtained by taking the hub token of copy 2 first, then all of copy 1, then the remaining ten tokens of copy 2 in their factor order. The proof uses the following factor word, read from left to right. Here $F$ is the destination hub edge, $P_i$ the destination edge from 0 to an even vertex $i$, and $S_i$ the destination edge from 11 to an odd vertex $i$.

The factor word and the individual and joint endpoint tests appear in the table and the discussion below. Here a port means an old vertex that can serve as an end of a boundary connection. In the table, positions are numbered from 1 in each factor, and $b_k$ always denotes the edge from $k-1$ to $k$, independent of its word position. The port data used in the insertion argument are as follows. In copy 2 only the blocks of $b_3$ and $b_5$ need source-path extraction. The blocks $P_4/b_4$ and $P_2/b_2$ can be assigned all right, and a prefix selection gives the old source edge or the displayed destination edge. After the place where the $b_5$ list is inserted, the remaining ordinary blocks are $P_4/b_4,S_9/b_{10},P_2/b_2$. Those prefix-effective edges remain within the shores of $b_5$ when $b_5$ is cut. After the place where the $b_3$ list is inserted, the only remaining ordinary block is $P_2/b_2$, whose prefix-effective edges remain below the $b_3$ cut.

Replace each subdivided arm at a source-path vertex provisionally by its first source cap. An unsubdivided arm supplies its destination endpoint as provisional cap. Call a cap external to copy 2 if it lies in copy 1 away from vertex 0. On each of the two paths for $k=3,5$ in copy 2, find the last vertex $y$ with external provisional cap $z$ in physical order from $u_k=k-1$ to $v_k=k$. If none exists, make no change. Otherwise separate the leading portion from $u_k$ to $y$ from the residual portion $y$ to $v_k$. Use the leading portion as its own list, with root token containing $yz$. In the residual construction temporarily use $u_k$ as its left endpoint. This temporary presentation identifies vertices for the proof of the ordinary block. The final word uses the actual endpoints and distinct physical labels.

The extracted list uses the original $k$-cut bits, with $y$ on the one side, and has every marker assigned right. Apply the source-list rule with the leading path ending at $y$, using $yz$ as its root edge. Its root therefore comes first, followed by the reversed outside-to-root list. No residual marker represents $y$. An empty selection supplies $u_ky$. Selecting the root supplies $zy$, as does any nonempty prefix. A nonempty interval of its right wing supplies one edge across the original cut when $y$ is assigned the bit of $v_k$. In each case unused path pieces have single attachments. The proof of the extracted-list rule comes from the same source component test as the ordinary block, with its root destination edge $yz$ and no destination rays.

Construct the ordinary word on the residual blocks using the table. For the interval tests contract all singly attached pieces as in Section 4. In copy 2 a one cap is always internal because each initial one shore excludes 0. At positions 3 and 5 the extraction removes all external provisional caps on the source path. An external nearest cap on a destination ray is sent right. The other positions after position 1 send all external requests right. Thus a later left boundary in copy 2, except at position 1, has both effective endpoints in copy 2.

\noindent\textbf{Ordinary intervals.} The cases are a single block, two boundaries in one copy, copy 1 to copy 2, and copy 2 to copy 1. An interval entirely within a single block passes the initial cut test. Otherwise, each copy sees an interval in its own order. First suppose both boundaries belong to the same copy. The other copy contributes an internal tree: it uses either all source edges, all destination edges or just the full first exchange of copy 2 with the other source edges. Contract this tree to 0. Any external endpoints in the boundary tests now follow 0, so the individual and joint factor tests apply.

If the earlier boundary is in copy 1 and the later one in copy 2, copy 2 sees a prefix beginning at its first block. Its last effective edge is internal by the preceding observation. The full preceding exchanges and this edge give a tree by the left test in copy 2. Contract that tree to 0; the remaining suffix in copy 1 passes its right test.

The last possibility is that the interval starts in the first block of copy 2 and ends in copy 1. All requests at that first position face left. The suffix of the first block therefore contributes either $b_1$ or $F$, both internal. Indeed, a suffix reaching the root completes the following rays, and the root-free part of a following ray changes no old connection. With all other source edges of copy 2 retained, this again gives a tree. Contract it to 0 and apply the left test to the prefix in copy 1. This proves SI for the ordinary middle word.

\noindent\textbf{Intervals meeting a delayed list.} Insert the extracted list for $b_5$ before $P_4/b_4$ and the list for $b_3$ before $P_2/b_2$. Denote the ordinary residual blocks by $R_k$ and the later extracted lists by $Y_k$. Their order when both exist is $R_3<R_5<Y_5<Y_3$. For any interval of the resulting word, deleting the inserted positions yields an interval of the ordinary word. Each extracted root is the first token of its list. Thus an interval meeting a list but omitting its root must start inside that list, and all earlier blocks are untouched. If no extracted list is selected, undo the temporary identification by restoring its path with the attachment at $u_k$.

\begin{center}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Selection at $Y_k$ & Treatment of the corresponding residual block $R_k$ \\
\midrule
Root selected & If the residual root is selected, move a singly attached piece. Otherwise use a lower path to 0 independent of the removed attachment. \\
Rootless suffix & The residual block is untouched. Contract $y$ to $v_k$ along the unchanged path and use the effective edge across the cut. \\
\bottomrule
\end{tabularx}
\end{center}

Suppose a selected $Y_k$ includes its root. It changes the attachment from $u_k$ to the external cap $z$. If the root of $R_k$ is also selected, the component at $y$ of the residual source forest is singly attached. Moving it preserves the ordinary effective tree, regardless of the destination-ray selections. If the $R_k$ root is absent, the interval starts after it and leaves all source edges of copy 1 unchanged. Both $z$ and 0 are connected there. The port tests also give an independent path from $u_k$ to 0. For $k=3$ this uses the unchanged $b_1$ and $b_2$ or $P_2$. In this argument the path is needed after removing the attachment being changed, so the route must stay below the $k$-cut. For $k=5$ it uses $b_1$, the original or reattached $b_3$ connection, and $b_2/P_2$ and $b_4/P_4$. The $P_2$ and $P_4$ alternatives already reach 0 directly. If the lower connection is reattached, it reaches 0 through the untouched first copy. If both extracted roots are selected, make the attachment changes in the order $3,5$. In each step we are testing the tree with the preceding change already made. The independent lower path in the second step includes the possibility that vertex 3 now attaches to the external shore. Replacing an attachment by another one in the same deletion component preserves treehood.

For example, in copy 2 split each of $b_3,b_5$ at a single $y_k$ with a two-edge arm to vertex 0. Give its interior vertex a source spoke to vertex 1 of copy 1. Each $Y_k$ then consists of its root alone. Subdivide $P_{10}$ and $P_8$ once each with a source spoke to vertex 2 of copy 1. These right-assigned ray tokens precede their residual roots. The interval from $Y_5$ through $Y_3$ takes neither residual root nor any exterior token. After changing 3, vertex 3 reaches 0 through copy 1. The selected $P_4$ already connects 4 to 0 independently of the attachment at 5. Ending instead just after $Y_5$ leaves the lower connection at 3 unchanged. Starting at the first exterior token and ending at $Y_3$ takes both residual roots and both arm interiors, so the singly attached pieces now use 0 itself.

The remaining possibility starts strictly within the right wing of some $Y_k$. The interval can meet only one extracted list in this way. If it starts in $Y_3$, $Y_5$ is already past. If it starts in $Y_5$, it can reach $Y_3$ only by including that list's root. Its residual block is untouched, so contract the unchanged path from $y$ to $v_k$. All later effective selections preserve both connected shores of the old $k$-cut. For $k=3$ there is only the internal lower-edge choice at $P_2/b_2$. For $k=5$ the three later ordinary blocks have the cut-preserving choices listed above. A possible selection of $Y_3$ is empty or a prefix. It retains the lower connection, possibly through its external cap. The effective edge of the partial $Y_k$ joins the two shores, proving the remaining interval case.

\noindent\textbf{Intervals reaching an arm.} Finally restore the full arms at the outside of the middle word. Place the extra arm tokens before the middle word for right-facing markers and for extracted roots, and after it for left-facing markers. A selected marker can receive a different cap only if the interval reaches the exterior collection containing its first extra token. For an ordinary marker the interval then crosses its ordinary root. For a nonroot marker in an extracted list it crosses the extracted root. In either case the source-path piece of that marker has a unique attachment. For the extracted root itself the interval reaches the earlier ordinary root, so the affected residual component is singly attached regardless of the new cap. This last point is needed because the path proof for an interval omitting the ordinary root uses the original external location of the cap. For a fixed interval, keep the selected path segments and destination rays fixed. Temporarily collapse each arm to its effective attachment. The selected source cuts determine the pieces before any cap is changed. Each moving attachment belongs to a piece with just one anchor, so two moving attachments cannot belong to the same piece. Detach these pieces together. The remaining tree on the old vertices, with its effective connections, stays connected. Each new cap is an old vertex of that tree. Reattaching all the pieces there preserves treehood, even if several caps coincide. This also covers a change at an extracted root together with changes at other markers. Restoring the arm interiors only adds the outward forest of Section 4. Applying the construction to the fixed expansion of Section 6 produces a child with an SI ordering and with no SI ordering obtainable by a contiguous lift of an old SI word. Both conclusions concern the same physical pair.

\subsection{Factor word and boundary data for Section 7}

\begin{center}
\begin{tabular}{ccc}
\toprule
Position & Destination label & Source index \\
\midrule
1 & $F$ & 1 \\
2 & $S_1$ & 11 \\
3 & $P_{10}$ & 3 \\
4 & $S_3$ & 9 \\
5 & $P_8$ & 5 \\
6 & $S_5$ & 7 \\
7 & $P_6$ & 6 \\
8 & $S_7$ & 8 \\
9 & $P_4$ & 4 \\
10 & $S_9$ & 10 \\
11 & $P_2$ & 2 \\
\bottomrule
\end{tabular}
\end{center}

The factor assignment sends position 1 left and positions 6--11 right. This includes all requests of the first copy, with vertices of the other copy represented by 0. At positions 2--5 it sends a request right exactly when its cap pair meets the indicated set, respectively $\{0\}$, $\{11\}$, $\{0,1,2\}$ and $\{9,10,11\}$. In a within-factor test every external vertex follows 0. For copy 2 use the same rule, with one additional right choice. At positions 3 and 5 send $(z,v_p)$ right if $z$ is external and $v_p$ is the old one endpoint. This is the request of a zero-side ray with external nearest cap. In the ordinary word keep all pairs in copy 1 and all internal pairs in copy 2. In copy 2 a one cap cannot be external; keep a pair with external zero cap only at position 1 or when assigned right. This covers the actual choices. At 2 and 4 an external vertex projects to 0 and hence forces right. At 3 and 5 all source-path external caps have been removed with the leading portion, and the additional right choice handles the rays. At later positions everything goes right. In particular every left palette of copy 2 after its first token is internal.

For two positions within a factor, take the interior exchanges in that factor alone. All external vertices then project to 0. For these two-boundary tests let the removed source edges have types $XM$ and $MY$, where $X,M,Y$ are the three components of the selected interior forest. With integer ranges inclusive, all potentially mixed positions are as follows.

\begin{center}
\begin{tabular}{cccc}
\toprule
Positions & $X$ & $M$ & $Y$ \\
\midrule
$(2,3)$ & $\{11\}$ & $3{:}10$ & $0{:}2$ \\
$(2,4)$ & $\{11\}$ & $(0{:}2)\cup(9{:}10)$ & $3{:}8$ \\
$(2,5)$ & $(0{:}2)\cup(9{:}10)$ & $\{3,4,11\}$ & $5{:}8$ \\
$(3,4)$ & $0{:}2$ & $3{:}8$ & $9{:}11$ \\
$(3,5)$ & $0{:}2$ & $\{3,4,9,10,11\}$ & $5{:}8$ \\
$(4,5)$ & $9{:}11$ & $5{:}8$ & $0{:}4$ \\
\bottomrule
\end{tabular}
\end{center}

For example, at $(2,5)$ the interior exchanges insert $P_{10}$ and $S_3$ in place of $b_3,b_9$. The omitted edges are $b_{11}=(10,11)$ and $b_5=(4,5)$. Their shared component contains 11 and 4, so $M=\{3,4,11\}$. At 2 every right request has zero cap 0. Both stars join $X$ to $M$. At 5 the left stars join $Y$ to either $X$ or $M$. Together the two stars therefore span the three components.

For consecutive positions in the table a later left edge cannot meet $X$. For the three other pairs the earlier right substitutions have type $XM$. Both properties exclude two diagonal $XY$ edges. The extra right option at 3 stays of type $XM$ in both subsequent rows. Position 5 has no subsequent position with a left assignment. Here are the individual tests in a form that also explains the right choices. At positions 2 through 5 the sets of vertices changing bit at least once on the left are exactly the four displayed sets. The corresponding sets on the right are $3{:}9$, $4{:}8$, $5{:}7$ and $\{6\}$. For each position the two changing sets are disjoint and lie on the same initial shore, with bits $0,1,0,1$ respectively. A request uses only one cap on that shore. If it meets the left-changing set, neither cap can change on the right. Otherwise both caps retain their bits on the left. At 1 the left test is empty, and at 6 through 11 the right tests change no bit. To reproduce these sets, for each position delete its source edge and successively exchange the adjacent tokens, nearest first, on the tested side. Record the symmetric difference of the component at the one endpoint with its initial component, taking the union over the successive exchanges. The extra choice at 3 and 5 uses an external zero cap projecting to 0 and the initial one endpoint, both right-good.

The finite check for the ordinary word can also be performed directly on the 23 old vertices. Label vertex 0 once, the nonzero vertices of copy 1 as 1 through 11 and those of copy 2 as 12 through 22 in increasing local order. The following loops specify the tests; the Lean certificate uses supersets of the resulting palettes.

\begin{enumerate}
\item Check each interval of the 22-token word by taking its destination edges and the source edges outside it. At each position compute its two initial shores, and form the two palettes from the four old endpoints and the caps of the kept requests on the respective sides.
\item For each of the 231 pairs of positions, use the destination edges strictly between them and the source edges strictly outside them. Compute the three component identifiers by joining the endpoints of each selected edge.
\item For the earlier right palette and the later left palette separately, take every pair of vertices of opposite initial bits and replace the vertices by their component identifiers. For every choice of one pair from each list, check that neither is a loop and the two unordered pairs are distinct. On three components this is exactly the tree test.
\end{enumerate}

The finite tests concern the old vertices only. The single-attachment and two-anchor arguments explain why no bound on the lengths of the new paths is needed.

\section{Scope, further extensions, and assurance}

\subsection{Scope and further directions}

The obstruction concerns the order of blocks. The construction for the same core shows why this distinction matters. Baumgart’s conjecture \cite[Conjecture 8]{baumgart} remains open for arbitrary complementary spanning trees. The bound on the number of vertices of combined degree at least four does not control the general case.

\subsection{Research standard, status and verification}

The Lean development uses physically labelled edges and states the tree test directly for each interval. In particular, the rank-22 counterexample checks the complete old-word quantifier. For each old SI word of that core, an inversion family excludes every contiguous lift, including all internal matchings and orders. The claim that one fixed child defeats all old words is separate. Lean checks the fixed child as a pair of complementary spanning trees and excludes every contiguous lift on that physical graph. The joint theorem also proves unrestricted SI on this same child. The trees each have exactly 30,058,453,718 edges. The formal rank computation uses the 22 path lengths. For the factor word in Section 7.1, Lean checks the six rows by physical reachability and the four pairs of changing sets over all allowed lengths. A separate Python script reads the TeX source and checks the factor data. It does not read the PDF or test the delayed schedule. Under the cap and placement hypotheses of the ordinary middle word, Lean also checks the 22 endpoint lists, all 231 pairs of positions and the arbitrary-length ordinary SI conclusion. The normalized positive theorem uses an exhaustively qualified six-vertex bank and a separate arbitrary-length expansion argument. Its scope includes all normalized families of the specified block and arm type.

For Theorem A, the two intermediate equivalences \nolinkurl{all_source_iff} and \nolinkurl{short_source_iff} use the prescribed pairing of Section 4.1. Their single token map allows reordering those pairs. The forward implication of Theorem A can use that construction. Its converse must allow arbitrary pairings. The proof in \nolinkurl{theoremA} takes an arbitrary physical contiguous lift and reads two maps, one per colour. They agree on the old block index and may differ within it. Lean proves the equivalence for all physical source-only expansions and separately for the zero-or-two restriction. The converse uses the simultaneous inversions of Section 2.

For mixed expansions the input gives the old vertices, the labelled paths, arms and spokes of Section 1, their incidences and the two colour lists. Lean derives the partition, provisional caps and identification of live labels from those data. It does not need a decomposition algorithm for an unmarked graph. At positive rank the first token supplies a vertex and a label for auxiliary defaults. The empty case uses the empty word on a single old vertex.

The declaration \nolinkurl{theoremB} covers the small-core clause only. The combined-degree claim uses \nolinkurl{six_heavy_si}, and \nolinkurl{ten_vertex_si} gives the ten-vertex consequence. The two distance statements use \nolinkurl{graphic_distance_nine} and \nolinkurl{cographic_distance_nine}. For Theorem C the first existential in \nolinkurl{theoremC} alone leaves the factor colours unspecified. Its proof uses \nolinkurl{witnessFactor.W}, whose bank fields certify the two prescribed colours and full coverage. The factor SI and compatibility proofs use that very word.

Section 5 is checked through the arbitrary physical input, the two degree reductions, the path partitions and the identification of vertices and live edges. The basis results use a finite graph presentation. A graphic basis is a duplicate-free list of ground edges forming a forest that preserves all connections of the ground graph. For the cographic result its complement has this property. The Lean statements retain the common edges in every interval and check both colour lists against the two set differences. The distance bound uses the destination difference for graphic bases and the source difference for cographic bases. For Theorem D the same path data suffice for the two-factor core. The formal proof checks the delayed schedule, both insertion windows and the return to the physical labels. The proof map identifies the hypotheses for all four theorems.

\subsection{AI assistance and actual human assessment}

The December 2026 development used two Astra High research returns for the obstruction and the delayed construction, and an earlier mixed-core analysis. Claude Fable 5.2 reviewed that earlier argument, including its exceptional seed, and supplied a simplification of the retention rule. The proof here uses a compatible word even for that seed, so no retention branch is required. Those examinations were of precursor work.

The author's published AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6, editorial edition 2 \cite{standard}, and its readability companion \cite{guide} govern this work. Theorems A--D have candidate status, meaning that the results are provisional. The verification route is a Lean proof with a staged source rebuild and separate kernel replay. The author selected the questions, commissioned the checks and takes responsibility for the paper. OpenAI Codex developed the formal proofs, checked the constructions and prepared the text. No qualified human examination is recorded. Claude Opus 5.6 reviewed Revision 4 on 24 December 2026 in a fresh conversation. It rebuilt the 911 modules on Linux and replayed them separately. Its review prompted the corrections to the shore argument and component table in Section 7.1, the attribution to Baumgart and the supplementary signature checks. It also supplied worked reconstructions used in this revision. In a fresh conversation the same model reviewed Revision 6, rebuilt and replayed its 929 modules and identified the pairing restriction in the intermediate source tests. It supplied an alternative proof for free pairings. This edition uses the graph proof developed separately by Codex. The Revision 6 examination predates these graph proofs.

Claude Fable 5.2 examined Revision 7 in a fresh conversation. It independently reconstructed the free-pairing test from the manuscript and checked 10,234 small-core SI words. It also enumerated the factor words. Its received report records a partial rebuild. OpenAI's ChatGPT reviewed the initial Version 1 draft, independently checking the six-vertex bank, ordinary boundary tests and sample mixed expansions. It inspected selected Lean sources and records without running Lean. These reviews prompted the distinctions between the formal statements below, the added interval explanations and the clarification of rebuild requirements.

ChatGPT examined the corrected Version 1 draft before the final factor-data extension. It tested all 2,460 representative words and their assignments, the small inversion and the ordinary delayed schedule, including its boundary palettes. It inspected selected graph proofs and checked the supplied records without running Lean. Its report prompted the more detailed explanations of simultaneous arm substitutions and the two wing prefixes.

ChatGPT then examined the 945-module draft, checked the records, ran the factor script and independently enumerated the 36 short inversion orders and checked the fixed-child rank arithmetic. It inspected selected arguments without running Lean or checking original citations. Its report prompted the additional prefix and delayed-list examples, the clarification of the factor check and the fresh-object instructions.

\subsection{Tools and computational resources}

The formal development targets Lean 4.19.0. The original statement and axiom audit covers 24 named results. A supplementary check prints the statements and axioms of the two degree reductions, and a further audit checks seven statements for the fixed-word criterion and transport, giving 33 names. The physical graph extension adds 20 signatures. Seven further statements check the factor data of Section 7.1, bringing the total to 60. The trust base includes Lean's kernel and the standard axioms of propositional extensionality, choice and quotient soundness. The implementation checks finite certificates inside the proofs. The reference build used a single worker and exact finite data. The build and replay both resumed from checked prefixes. The support archive includes the continuation scripts. The kernel replay used a fresh process for each target module.

\subsection{Reproducibility and supporting material}

The archive for Version 1 contains all 945 modules, the build and replay records, and a verifier for those records. The second stage uses the 911 original objects for 18 further modules. The third stage builds and replays 14 modules against those 929 checked objects. The fourth stage checks the factor data in two modules against the 943 preceding objects. These extension drivers require exact predecessor object hashes and compare the new objects and audit output to the reference run. If a platform produces different hashes, the strict reproduction stops. The archive verifier checks consistency of the supplied files and records against their pins. It neither runs Lean nor independently establishes the history of those records. The \href{https://doi.org/10.5281/zenodo.25631948}{\textbf{theorem and hypothesis map}} is in \nolinkurl{assurance/THEOREM_HYPOTHESIS_MAP.md}. For statement checks and the scope of the kernel replay see \nolinkurl{assurance/VERIFICATION_REPORT.md}. The \href{https://doi.org/10.5281/zenodo.25631948}{\textbf{Lean rebuild instructions}} are in \nolinkurl{lean/REBUILD.md}.

\subsection{Reuse and declarations}

The original material is offered under CC0 1.0 Universal. Cited works retain their applicable rights. 

\subsection{Comments and Corrections}

The author welcomes comments, questions and suggested corrections at \url{https://tally.so/r/XxVr7O}. Please include the edition and statement or page when possible. The author will preserve released editions and link substantive corrections to the affected version.

\end{document}